\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{lmodern}
\ifdefined\pdfglyphtounicode
\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{summationtext}{2211}
\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{radicalbig}{221A}
\pdfglyphtounicode{braceleftbig}{007B}
\pdfglyphtounicode{bracerightbig}{007D}
\pdfglyphtounicode{uniontext}{22C3}
\pdfglyphtounicode{uniondisplay}{22C3}
\fi
\usepackage{microtype}
\usepackage{etoolbox}
\usepackage[width=151mm,top=28mm,bottom=29mm,footskip=11mm]{geometry}
\usepackage{enumitem,titlesec,needspace}
\usepackage[unicode,hidelinks,bookmarksnumbered,pdfencoding=auto,psdextra]{hyperref}
\hypersetup{pdfauthor={Adam Henriksson},pdftitle={A Mean-Value Approach to Erd\H{o}s Problem 323},pdfsubject={A proof of both lower bounds conjectured by Erd\H{o}s}}
\setlist{leftmargin=1.8em,topsep=5pt,itemsep=3pt,parsep=0pt}
\setlist[enumerate]{label=\textup{(\roman*)}}
\titleformat{\section}[block]{\normalfont\normalsize\centering\scshape}{\thesection.}{.45em}{}
\titleformat{\subsection}[runin]{\normalfont\bfseries}{\thesubsection.}{.45em}{}[.]
\titlespacing*{\section}{0pt}{2.4ex plus .6ex minus .3ex}{1.25ex plus .2ex}
\titlespacing*{\subsection}{0pt}{1.7ex plus .4ex minus .2ex}{.55em}
\newcommand{\lead}[1]{\par\addvspace{5pt}\noindent\textit{#1.}\enspace\ignorespaces}
\newcommand{\statement}[2]{\par\addvspace{8pt}\Needspace{4\baselineskip}\noindent
  \textbf{#1}\if\relax\detokenize{#2}\relax\else\upshape\space(#2)\fi.\enspace\ignorespaces}

\newcommand{\source}[2]{\href{#1}{#2}}
\AtBeginEnvironment{thebibliography}{\small}
\newcommand{\details}[2]{\href{#1}{\emph{#2}}}
\newcommand{\proofend}{\unskip\nobreak\hspace{.5em}\hfill\(\square\)}

\newcommand{\QQ}{\mathbb Q}
\newcommand{\NN}{\mathbb N}
\newcommand{\ZZ}{\mathbb Z}

\newcommand{\PP}{\mathbb P}
\newcommand{\floor}[1]{\lfloor #1\rfloor}

\newcommand{\eps}{\varepsilon}
\newcommand{\st}{\,:\,}
\newcommand{\OF}{\mathcal O}

\newcommand{\rep}{\rho}
\newcommand{\pg}{p_{\mathrm g}}
\newcommand{\kap}{\kappa}

\begin{document}
\begin{center}
  \vspace*{-6pt}
  {\fontsize{15.5}{18}\selectfont\bfseries A Mean-Value Approach to Erd\H{o}s Problem 323\par}
  \vspace{4pt}
  {\fontsize{12}{13.6}\selectfont\mdseries\upshape A proof of both lower bounds conjectured by Erd\H{o}s\par}
  \vspace{10pt}
  {\normalsize Adam Henriksson\par}
  \vspace{2pt}
  {\small\mdseries\upshape Revised 21 December 2026\par}
  \vspace{3pt}
\end{center}
\begin{list}{}{\setlength{\leftmargin}{2.4em}\setlength{\rightmargin}{2.4em}
  \setlength{\topsep}{5pt}\setlength{\parsep}{0pt}}
  \item[]\small\textsc{Abstract.}\enspace Let $f_{k,m}(X)$ be the number of integers in $[0,X]$ which are sums of $m$ nonnegative $k$th powers. Erd\H{o}s asked how large this number is when $m\le k$. We show that $f_{k,m}(X)\asymp X^{m/k}$ for $1\le m<k$ and that $f_{k,k}(X)\gg_{k,\varepsilon}X^{1-\varepsilon}$ for every $\varepsilon>0$. For $m=k\ge3$ the bound follows from a theorem of Davidson and Wooley. For $m<k$ we count equal sums of $k-1$ positive $k$th powers. We present a computer-assisted proof, verified in Lean 4. The results have not been independently reviewed.
\end{list}
\vspace{4pt}

\section{Introduction}
For positive integers $k,m$ and $\NN=\{0,1,\ldots\}$, let
\[
 f_{k,m}(X)=\#\bigl\{n\in\NN\st n\le X,\
       n=x_1^k+\cdots+x_m^k\ \text{for some }x\in\NN^m\bigr\}.
\]
We count an integer only once. For example, the two representations $1729=1^3+12^3=9^3+10^3$ give just one integer in the count for $f_{3,2}(1729)$. There are at most $(1+\floor{X^{1/k}})^m$ choices of the summands. For $m<k$, Erd\H{o}s asked whether the number of different sums is of the same order as this upper bound. For $m=k$ the question is whether there are at least $cX^{1-\varepsilon}$ different sums for every $\varepsilon>0$, with $c=c(k,\varepsilon)>0$. See Erd\H{o}s and Graham~\cite{eg} and Problem~323 in~\cite{problem}. We let $X$ tend to infinity through the positive integers.

\statement{Theorem 1}{} For positive integers $k$ and $m$ we have
\begin{align}
  X^{1-\eps}&\ll_{k,\eps} f_{k,k}(X) &&(k\ge1,\ \eps>0), \tag{i}\\
  f_{k,m}(X)&\asymp_{k,m}X^{m/k} &&(1\le m<k). \tag{ii}
\end{align}
For $k=2$ Landau~\cite{landau} proved the stronger result $f_{2,2}(X)\sim cX/\sqrt{\log X}$ for a positive constant $c$. Part (i) leaves open whether $f_{k,k}(X)=o(X)$ for $k>2$.

For $k\ge3$ we use the work of Davidson and Wooley~\cite{dw} in two ways. Their Theorem~1.2 gives (i) by Cauchy--Schwarz. To prove (ii) we follow their proof of Theorem~4.3 with $2k-2$ variables in place of $2k$. With two fewer variables the two parts of the count are both $O_k(B^{k-1})$ in a box of side $B$. This gives (ii) first for $m=k-1$ and then for all smaller $m$. Sections 2 and 3 give the proof. In Sections 4--6 we consider a stronger question about the number of representations of an individual integer.

\lead{Choice of scale} For a positive integer $B$, write $[B]=\{1,\ldots,B\}$ and
\[
 S_j(B)=\{x_1^k+\cdots+x_j^k\st x\in[B]^j\}.
\]
We allow repeated coordinates. Taking $B=\floor{(X/m)^{1/k}}$ for $X\ge m$ gives
\[
 mB^k\le X,\qquad X^{m/k}\le (m2^k)^{m/k}B^m,\qquad
 |S_m(B)|\le f_{k,m}(X). \tag{1}
\]
Indeed $1\le B$ and $(X/m)^{1/k}<B+1\le2B$. For the lower bounds we can therefore restrict ourselves to positive summands.

\Needspace{10\baselineskip}
\section{Equal sums of \texorpdfstring{$k-1$}{k minus one} powers}
Let $k\ge3$ and put $r=k-1$. Denote by $E_r(B)$ the number of ordered pairs $x,y\in[B]^r$ for which $\sum_i x_i^k=\sum_i y_i^k$.

\statement{Lemma 1}{} For each $k\ge3$ there exists $C_k>0$ such that
\[
                       E_r(B)\le C_k B^r\qquad(B\ge1).                 \tag{2}
\]

\par\smallskip\noindent\textit{Proof.}\enspace
Put $z=(x_1,\ldots,x_r,y_1,\ldots,y_r)$. Then $z$ belongs to $[-B,B]^{2r}$ and satisfies
\[
  \sum_{i=1}^{2r}a_i z_i^k=0,\qquad
        a_i=1\ (i\le r),\quad a_i=-1\ (i>r).
\]
It suffices to count all the solutions in this larger box. Suppose first that $B=Q^2$ with $Q\ge1$ integral.

We use Davidson and Wooley~\cite[Lemma~4.1]{dw} with $d=2$. Their hypothesis is weak Bombieri--Lang over $\QQ$, which they deduce from Theorem~C of~\cite{vojta} (see~\cite[Theorem~1.1]{dw}). In Lean, Davidson's argument~\cite{waring} uses the exceptional sets supplied by the uniform Bombieri--Lang theorem of Alp\"oge, Anonymous and Claude~\cite{ubl}. For each $k$-element subset $J$ of the coordinates there are a nonzero polynomial $H_J\in\QQ[z_i:i\in J]$ and a constant $c_J$ such that, for every $Q$ and every $\lambda\in\QQ$,
\[
 \#\left\{z_J\in[-Q^2,Q^2]^J\cap\ZZ^J\st
        \sum_{i\in J}a_i z_i^k=\lambda,\ H_J(z_J)\ne0\right\}
            \le c_J Q^2.                                               \tag{3}
\]
The same $H_J$ works for all $Q$ and $\lambda$. This uniformity allows us to vary the coordinates outside $J$.

Fix $J$ and count the solutions with $H_J(z_J)\ne0$. The complement of $J$ has $2r-k=k-2=r-1$ coordinates, giving at most $(2B+1)^{r-1}$ choices. Those choices specify $\lambda=-\sum_{i\notin J}a_i z_i^k$. Summing (3) over $J$ therefore gives at most
\[
 (2B+1)^{r-1} B\sum_{|J|=k} c_J \ll_k B^r .
\]

It remains to count those $z$ for which $H_J(z_J)=0$ for every $J$. We may now disregard the equation $\sum_i a_i z_i^k=0$. As in~\cite[proof of Theorem~4.3]{dw}, the simultaneous vanishing of the polynomials gives the bound $O_{k,(H_J)}(B^{k-1})$. We give the elementary induction used in~\cite{waring}.

For each $k$-element subset of $n$ variables, fix a nonzero polynomial in those variables. We prove by induction on $n$, for all $k\ge1$ simultaneously, that there are $O(B^{k-1})$ common zeros in $[-B,B]^n\cap\ZZ^n$. The constant may depend on $n$ and the polynomials. If $n<k$ this follows by counting the box, and if $k=1$ each coordinate has only boundedly many choices. Otherwise, view the equations involving the last variable as polynomials in it and choose a nonzero coefficient on each $(k-1)$-subset of the other variables. The equations not involving the last variable leave $O(B^{k-1})$ choices for the first $n-1$ coordinates by induction. If any chosen coefficient is nonzero there, the last coordinate is a root of a nonzero polynomial of bounded degree. If all the chosen coefficients vanish, we apply the induction hypothesis with $k-1$ in place of $k$. We then have $O(B^{k-2})$ choices for the first $n-1$ coordinates and at most $2B+1$ for the last. This completes the induction. In our case $n=2r$ and $k-1=r$.

Finally take $Q=\floor{\sqrt B}+1$. Then $B\le Q^2\le4B$. Every pair counted by $E_r(B)$ is counted by $E_r(Q^2)$, so (2) follows on increasing the constant by a factor of at most $4^r$.\proofend

\Needspace{10\baselineskip}
\section{Proof of Theorem 1}
\subsection{Fewer than \texorpdfstring{$k$}{k} summands}
Let $\rep_j(s)$ be the number of positive ordered tuples in $[B]^j$ that represent $s$. Counting the same pairs by their common sum and applying Cauchy--Schwarz give
\[
  \sum_s\rep_r(s)=B^r,\quad \sum_s\rep_r(s)^2=E_r(B),\qquad
  B^{2r}\le |S_r(B)|E_r(B).
\]
Thus $|S_r(B)|\ge B^r/C_k$. To go from $r$ summands to fewer, observe that
\[
 S_{j+1}(B)=\bigcup_{u=1}^{B}\bigl(u^k+S_j(B)\bigr)
 \quad\Longrightarrow\quad |S_{j+1}(B)|\le B|S_j(B)|.
\]
Hence each time we drop a summand the number of different sums decreases by a factor of at most $B$. Induction from $r$ down to $m$ yields $B^m\le C_k|S_m(B)|$ for $1\le m\le r$. Applying (1) proves (ii) for $k\ge3$. When $m=1$, injectivity gives $f_{k,1}(X)=1+\floor{X^{1/k}}$, also covering $k=2$.

The exact exponent in (2) is needed here. An estimate of size $B^{r+\eps}$ would give only $|S_m(B)|\gg B^{m-\eps}$.

\subsection{\texorpdfstring{$k$}{k} summands, \texorpdfstring{$k\ge3$}{k at least three}}
Write $R_k(s)$ for the number of ordered representations by $k$ positive $k$th powers with no box restriction. Apply Davidson and Wooley~\cite[Theorem~1.2]{dw} with $P=X^{1/k}$ and an integer $d\ge2$ large enough that $2/(kd)\le\eps$. Each summand in a representation of $s\le X$ has base at most $P$. The bound $O_{k,d}(P^{k+2/d})$ for pairs of representations thus gives Hypothesis~$K^*$,
\[
 \sum_{1\le s\le X} R_k(s)^2 \ll_{k,\eps} X^{1+\eps}\qquad(\eps>0). \tag{4}
\]
Take $B=\floor{(X/k)^{1/k}}$. Every sum on $[B]^k$ lies in $[1,X]$, and $\rep_k(s)\le R_k(s)$. Another application of Cauchy--Schwarz gives
\[
 B^{2k}\le f_{k,k}(X)\sum_{1\le s\le X}R_k(s)^2
            \ll_{k,\eps} f_{k,k}(X)X^{1+\eps}.
\]
Since $X\le k2^kB^k$, division proves (i) for all $\eps>0$.

\subsection{The two smallest exponents}
For $k=2$, an ordered pair of positive integers $(u,v)$ with $u^2+v^2=s$ determines the Gaussian integer $u+iv$ of norm $s$. The number of such integers is at most $4\tau(s)$, where $\tau$ is the divisor function. Indeed, a prime $p\equiv1\pmod4$ occurring to exponent $a$ in $s$ gives $a+1$ ways to divide the exponent between the two conjugate Gaussian primes. A ramified or inert prime gives at most one choice, and there are four units. We also have $\tau(s)\ll_\eps s^\eps$ for $s\ge1$. Both bounds are available in PaperLib~\cite{paperlib}. With $B=\floor{\sqrt{X/2}}$ this yields $B^2\ll_\eps X^\eps f_{2,2}(X)$, and (1) finishes the argument. For $k=1$ all $X+1$ integers occur. This proves Theorem 1.\proofend

\Needspace{13\baselineskip}
\section{Uniform multiplicity for a homogeneous form}
Lemma~1 bounds the second moment. Can we bound the number of representations of each integer if we omit a fixed thin set of directions? For example, on $z=x+y$ we have
\[
      x^4+y^4+z^4=2(x^2+xy+y^2)^2.
\]
On this plane we are therefore counting representations by a binary quadratic form. The directions in the plane form a single projective line. The conjecture below is not used in the proof of Theorem~1.

\subsection{Exceptional directions}
Let $m\ge2$ and let $F\in\ZZ[x_1,\ldots,x_m]$ be homogeneous of degree $k>m$, with smooth zero divisor in $P=\PP^{m-1}_{\QQ}$. Write $H([x])$ for the maximum absolute coordinate in a primitive representative and $h=\log H$. Following the convention of~\cite[\S3.2]{brow}, we call a subset of $P(\QQ)$ \emph{thin} if it is contained in a finite union of proper closed sets and images of rational points under dominant generically finite maps of degree at least two from integral varieties of the same dimension.

\statement{Conjecture 1}{} Assume the truncated Vojta inequality for rational points. For each $\delta>0$ there exist a thin set $T$ and a constant $C_{F,\delta}$, independent of $n\ne0$, such that
\[
 \#\{x\in\ZZ^m\st F(x)=n,\ [x]\notin T,\ H([x])\ge |n|^\delta\}
                 \le C_{F,\delta}.                                      \tag{5}
\]
For primitive vectors, taking $\delta=1/(2k)$ would remove the height restriction up to boundedly many exceptions. Indeed $|F(x)|\ll_F H([x])^k$. Each direction contributes at most two vectors at a given nonzero level.

\subsection{One equation per level}
For a smooth projective geometrically integral variety $V/\QQ$, a reduced divisor $D$ with simple normal crossings and an ample class $A$, the rational point case of Theorem~A of~\cite{vojta} gives, for every $\eps>0$,
\[
   h_{K_V+D}(z)\le N^{(1)}(D,z)+\eps h_A(z)+O(1)                       \tag{6}
\]
off a proper closed set. Choose a positive integer $r$ with $r\delta>2$ and take $V=(\PP^{m-1})^r$. Let $A$ be the sum of hyperplane classes and $D$ the union of the pullbacks of $F=0$. Then $K_V+D=(k-m)A$. For $F(x_j)=n$, let $P(x_j)$ consist of the good primes at which $[x_j]$ reduces to a point of $F=0$. Each divides $n$. The truncated count in~\cite{vojta} counts a prime $p$ only once, with weight $\log p$, even if it belongs to several of the sets $P(x_j)$. Taking $\eps=1/2$ gives, off the exceptional set,
\[
 \tfrac12\sum_{j=1}^r h([x_j])
       \le \sum_{p\in\bigcup_j P(x_j)}\log p+C
       \le \log|n|+C.                                                   \tag{7}
\]
Let $h_0$ be the least of the $r$ logarithmic heights. By the height restriction in (5) and inequality (7), $rh_0/2\le\log|n|+C\le h_0/\delta+C$, so $h_0\le 2C\delta/(r\delta-2)$. There are finitely many rational directions of this bounded height. After removing them, every $r$-tuple lies in the exceptional closed set of (6).

As in~\cite[proof of Lemma~2.2]{dw}, multiply a nonzero equation of the exceptional locus by a monomial to give it the same degree $d$ in each block. If evaluations on the remaining directions spanned the dual of the space of degree-$d$ forms, their $r$-fold products would span the dual for multidegree $(d,\ldots,d)$, forcing the equation to be zero. Thus a nonzero form of degree $d$ vanishes on the remaining directions. The form may depend on $n$, but $d$ does not.

\Needspace{12\baselineskip}
\section{Families on the cover}
To relate the equation of Section 4 to a fixed projective variety, set
\[
 X_n=\{[x:w]\in\PP^m\st F(x)=nw^k\},\qquad
 \pi_n([x:w])=[x],\qquad X=X_1 .
\]
For $n\ne0$ the derivative criterion gives smoothness, and the projective dimension theorem gives geometric integrality. The projection $\pi_n$ is finite and surjective. Write $\pi=\pi_1$ and let $G=\mu_k$ act by multiplication on $w$. By adjunction $K_{X_n}=(k-m-1)\OF_{X_n}(1)$. Under the hypothesis of Section 4, pulling back its equation cuts out a proper subset of degree at most $kd$ on $X_n$.

\subsection{Families with at most one top form}
Work over an algebraically closed field of characteristic zero and use smooth projective models to define $\pg$ and Kodaira dimension. Write $\pg(W)$ for the dimension of the space of top forms on a smooth projective model of $W$. Suppose $K_X$ is trivial, $\dim X=v$, and a family of distinct integral $a$-folds with $0<a<v$ and $\pg\le1$ sweeps out $X$. Choose a reduced irreducible locally closed parameter locus $S$ in the Hilbert scheme with dominant incidence. We claim that $\dim S=v-a$.

Indeed, resolve the generic member and spread the resolution to a smooth projective family over a smooth open in $S$. Write $e$ for evaluation, $L$ for a general fibre and $c=v-a$. On the open of $L$ mapping isomorphically to the smooth locus of the member, the normal displacements give maps
\[
              \rho_y:T_sS\longrightarrow T_{e(y)}X/de(T_yL).
\]
They are surjective at general $y$ by generic smoothness. Their common kernel on a dense open is zero. A Hilbert tangent vector maps the ideal sheaf to the structure sheaf of the integral member, so vanishing on a dense open forces vanishing everywhere.

Contract the pullback of a volume form on $X$ against local lifts of $c$ fixed vectors in $T_sS$ and evaluate on vertical arguments. This gives a top form on $L$, independent of the lifts. If $\dim S>c$, take $0\ne u\in\ker\rho_{y_0}$ at a general $y_0$. Complete its image to a basis at another point $y_1$ where it is nonzero and the map is onto. The associated form vanishes at $y_0$ but is nonzero at $y_1$. A basis at $y_0$ gives an independent form, a contradiction. Dominance gives the reverse inequality.

\subsection{The equivariant fibration obstruction}
Let $k=m+1$. Suppose that $X$ admits a $G$-equivariant rational fibration with positive-dimensional base and geometrically integral, positive-dimensional general fibre. Resolve its graph by $p:Y\to X$ and $q:Y\to B$. For a general divisor $A$ in a $G$-invariant very ample system on $B$, put $D=p_*q^*A$. Its translates are numerically equivalent. Since $X/G=P$, the identity $\pi^*\pi_*D=\sum_{\gamma\in G}\gamma^*D\equiv kD$ makes $D$ ample.

Write $K_Y\sim R$ with $R$ effective and positive on every $p$-exceptional prime. The divisor $p^*D-q^*A$ is exceptional, so $bR-p^*D+q^*A$ is effective for $b$ large. On a general smooth fibre, $p^*D$ is big and $q^*A$ trivial. Thus a multiple of the canonical divisor of the fibre is the sum of a big divisor and an effective divisor, by adjunction. The general fibre is therefore of general type.

\Needspace{10\baselineskip}
\section{Twists and primitive points}
\subsection{Exceptional families on the twists}
Fix a degree bound. Consider proper geometrically integral subvarieties $W$ of $X$ of positive dimension and of degree at most this bound. Suppose $\pg(W)\le1$ and $W$ is not of general type. There are only finitely many Hilbert polynomials for a fixed degree bound in this ambient space. One can resolve the generic members and spread out these resolutions, stratifying by Noetherian induction. Invariance of plurigenera~\cite{siu} then controls the geometric genus on each stratum. For (5) one needs bounds on the exceptional subsets independent of the twist.

For a $G$-stable stratum let $I$ consist of pairs $(W,x)$ with $x\in W$ and put $J=I/G$. Away from the branch divisor, $I\simeq X\times_P J$ by the torsor property. Given a pair $(W_n,x_n)$ defined over $\QQ$ on $X_n$, choose $s^k=n$ and send $w$ to $sw$. Replacing $s$ by a conjugate changes the resulting pair on $X$ by an element of $G$. Its class in $J$ is therefore rational.

When $k>m+1$, the variety $X$ is of general type, so Lemma~2.3 of Davidson and Wooley~\cite{dw} places all these members in a proper closed subset of $X$. Indeed, if the incidence map were dominant, a transverse slice of the parameter space would make it generically finite and dominant. By ramification the resulting total space would be of general type. On a smooth model, restricting an ample plus effective decomposition of a multiple of the canonical divisor to a general fibre would then make that fibre of general type, a contradiction.

When $k=m+1$, the dimension formula in Section 5 makes every dominating incidence component generically finite. A component of $J$ of degree one over $P$ would then give a $G$-equivariant rational choice of a member through a general point of $X$. Projection to the Hilbert parameter space would yield the forbidden fibration of Section 5. Nondominant components and intersections of distinct conjugate components contribute only proper closed images. The remaining dominating components would thus give finitely many thin images.

\subsection{Reduction to low geometric genus}
For either degree range, a member $W$ not of general type with $\pg(W)>1$ has $0<\kap(W)<\dim W$. Consider its Iitaka fibration~\cite[\S2.1]{laz} over the function field of a parameter stratum. After resolution and Stein factorization the general fibre has Kodaira dimension zero. On a suitable open, a rational point lifts to a rational point and hence selects a fibre over the ground field. Its image is birational to that fibre and has $\pg\le1$. To carry out this reduction uniformly one needs to bound both the degree of the image and the degree of the subset excluded in lifting the point. We have no such uniform bounds here.

Taking the boundary divisor $D=0$ in (6) gives weak Bombieri--Lang over $\QQ$. Indeed if $K_V$ is big, then $aK_V-A$ is effective up to linear equivalence for some positive integer $a$. Off its support use $\eps<1/a$ in (6) to bound $h_A$ and apply Northcott's finiteness theorem in positive dimension.

As in the proof of Proposition~2.1 of~\cite{dw}, one can reduce the dimension of a member not defined over $\QQ$ by intersecting it with a distinct conjugate. The intersection contains all its rational points. For members of general type defined over $\QQ$, the uniform estimate~\cite[Lemma~2.2]{dw} applies under weak Bombieri--Lang. The difficulty in passing from the bounded-degree cut of Section 4 to (5) lies in treating the remaining families uniformly.

\Needspace{13\baselineskip}
\subsection{A counting consequence}
For $m\ge2$ at least $B^m/4$ tuples in $[B]^m$ are primitive. Indeed, at most $(B/d)^m$ tuples have every coordinate divisible by $d$. Summing over $d\ge2$ gives at most $B^m(1/4+\sum_{d\ge3}1/(d(d-1)))=3B^m/4$ nonprimitive tuples. Suppose we discard $o(B^m)$ primitive tuples in exceptional directions and each value of $F$ occurs at most $C$ times among the remaining tuples. Then at least $B^m/(8C)$ distinct values occur for large $B$. For a fixed thin set the required $o(B^m)$ estimate follows from the theorem of Cohen and Serre~\cite{cohen,serre} on rational points of bounded height in projective space, as discussed by Browning and Loughran~\cite[Theorem~1.2]{brow}. Indeed the primitive tuples above have height at most $B$ and their directions are distinct. Applied to $F=x_1^k+\cdots+x_m^k$, Conjecture~1 would therefore give another proof of Theorem~1(ii).

\Needspace{6\baselineskip}
\phantomsection
\pdfbookmark[2]{Use of AI tools}{aiuse}
\subsection*{Use of AI tools}
The research, the programs and a draft of this paper were developed with the assistance of AI models. The main AI contributions to the proof came from GPT-6.3 Astra. The author is responsible for the content.

\Needspace{28\baselineskip}
\phantomsection
\pdfbookmark[1]{References}{bib}


\begin{thebibliography}{99}
\setlength{\itemsep}{3.5pt}
\setlength{\parskip}{0pt}
\bibitem{eg} P.~Erd\H{o}s and R.~L. Graham, \emph{Old and New Problems and Results in Combinatorial Number Theory}, Monogr. Enseign. Math. \textbf{28}, Geneva, 1980.
\bibitem{problem} T.~F. Bloom (ed.), \emph{Erd\H{o}s Problems}, Problem 323. The Formal Conjectures Authors, \source{https://github.com/google-deepmind/formal-conjectures/blob/280e5a84ca27025aa43f8cc96d3ff972b7f4a3d6/FormalConjectures/ErdosProblems/323.lean}{statement in Lean~4}, commit 280e5a8.
\bibitem{landau} E.~Landau, \emph{\"Uber die Einteilung der positiven ganzen Zahlen in vier Klassen nach der Mindestzahl der zu ihrer additiven Zusammensetzung erforderlichen Quadrate}, Arch. Math. Phys. (3) \textbf{13} (1908), 305--312.
\bibitem{dw} M.~Davidson and T.~D. Wooley, \details{https://hexagonmath.org/2612.01182v2}{Bombieri--Lang, Hypothesis $K^*$, and Waring's problem}, Hexagon 2612.01182v2, 2026.
\bibitem{ubl} L.~Alp\"oge, Anonymous and Claude, \details{https://math.mit.edu/~drew/alpoge-anon-claude/project-04/index.html\#UniformBombieriLangProved}{Uniform Bombieri--Lang}, Project~04, Lean proof distributed by A.~V. Sutherland, MIT, 2026.
\bibitem{waring} M.~Davidson, \details{https://github.com/morley988/bombieri-lang-to-warings-problem-classical-lean/tree/ae8d0c4c0878824d5b6381776302a29dd7329ecf}{Classical Waring in Lean via Bombieri--Lang}, Lean~4 sources, commit ae8d0c4. See \source{https://github.com/morley988/bombieri-lang-to-warings-problem-classical-lean/blob/ae8d0c4c0878824d5b6381776302a29dd7329ecf/src/Foundations.lean}{the estimates for blocks and common zeros}.
\bibitem{paperlib} Google DeepMind, \details{https://github.com/google-deepmind/formal-papers/tree/7b664f60433b2251dcf2a08c1247a30110d89a99}{PaperLib}, commit 7b664f6. See the \source{https://github.com/google-deepmind/formal-papers/blob/7b664f60433b2251dcf2a08c1247a30110d89a99/PaperLib/NumberTheory/SmoothNumbers/DivisorTotient.lean}{divisor estimates} and the \source{https://github.com/google-deepmind/formal-papers/blob/7b664f60433b2251dcf2a08c1247a30110d89a99/PaperLib/NumberTheory/Zsqrtd/GaussianCounting.lean}{count of Gaussian integers of given norm}.
\bibitem{brow} T.~Browning and D.~Loughran, \details{https://arxiv.org/abs/1705.01999}{Sieving rational points on varieties}, Trans. Amer. Math. Soc. \textbf{371} (2019), 5757--5785.
\bibitem{vojta} OpenAI, \details{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/preprints/Vojtas-conjecture-and-strong-Bombieri-Lang-December-11-2026/paper.pdf}{Vojta's conjecture and strong Bombieri--Lang}, 11 December 2026, Theorem~A. See also the \source{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/lean/ComparatorChallenges/TruncatedVojta.lean\#L197-L204}{definition of the truncated count}.
\bibitem{siu} Y.-T.~Siu, \emph{Extension of twisted pluricanonical sections with plurisubharmonic weight and invariance of semipositively twisted plurigenera for manifolds not necessarily of general type}, in \emph{Complex Geometry}, Springer, 2002, 223--277.
\bibitem{laz} R.~Lazarsfeld, \details{https://link.springer.com/book/10.1007/978-3-642-18808-4}{Positivity in Algebraic Geometry I}, Springer, 2004.
\bibitem{cohen} S.~D. Cohen, \details{https://doi.org/10.1112/plms/s3-43.2.227}{The distribution of Galois groups and Hilbert's irreducibility theorem}, Proc. London Math. Soc. (3) \textbf{43} (1981), 227--250.
\bibitem{serre} J.-P.~Serre, \emph{Lectures on the Mordell--Weil Theorem}, 3rd ed., Vieweg, 1997, Theorem~13.3.
\end{thebibliography}
\end{document}